\documentclass[12pt]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,booktabs}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz-cd}
\tikzcdset{arrow style=tikz,diagrams={>=stealth}}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\author{Zhenyu Sun}
\date{}
\hypersetup{pdfauthor={Zhenyu Sun},pdfdisplaydoctitle=true}

\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathbb D}
\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathcal P}
\newcommand{\Q}{\mathcal Q}
\newcommand{\Sx}{\mathcal S}
\newcommand{\Sp}{\mathsf{Spc}}
\newcommand{\U}{\mathsf U}
\newcommand{\I}{\mathbb I}
\newcommand{\bx}{\square}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\Sec}{\operatorname{Sec}}
\newcommand{\Sub}{\operatorname{Sub}}
\newcommand{\Tm}{\operatorname{Tm}}
\newcommand{\Id}{\mathsf{Id}}
\newcommand{\Path}{\mathsf{Path}}
\newcommand{\PathP}{\mathsf{PathP}}
\newcommand{\comp}{\mathsf{comp}}
\newcommand{\fillop}{\mathsf{fill}}
\newcommand{\glue}{\mathsf{glue}}
\newcommand{\Glue}{\mathsf{Glue}}
\newcommand{\Corr}{\mathsf{Cor}}
\newcommand{\Eqv}{\mathsf{Equiv}}
\newcommand{\isEq}{\mathsf{isEquiv}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\KH}{K_H}
\newcommand{\KC}{K_C}
\newcommand{\qh}{Q_H}
\newcommand{\qc}{Q_C}
\newcommand{\yo}{\mathsf{y}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{A single-site proof of graded conservativity\\for De Morgan cubical type theory}
\hypersetup{pdftitle={A single-site proof of graded conservativity for De Morgan cubical type theory}}
\begin{document}
\maketitle
\begin{abstract}
We give a single-site proof of Peng's graded conservativity theorem for De Morgan cubical type theory with same-level gluing and face-valued quantification. We assume a Grothendieck universe with unbounded strongly inaccessible cardinals. The interpretation by marked paths induces an equivalence between the localizations of ordinary and pure cubical contexts. In particular, every cubical term of a translated type in a translated context is connected by a path to the image of an ordinary term.

The site is the collage of the translation on ordinary context categories. We give a slice criterion for preservation of dependent products and show how the cross arrows in the collage force compatibility of the two interpretations. Restriction to the cubical sieve then computes the comparison with syntax. The same ordered boxes detect weak equivalences on the site and on the sieve. We also compare strict contextual models and give level-polymorphic forms of two counterexamples to conservativity for altered primitive rules.
\end{abstract}
\tableofcontents

\section{The comparison problem}\label{sec:intro}
Suppose a cubical derivation constructs a type in an ordinary universe. To produce \emph{some} ordinary inhabitant of that universe one may simply take the unit type. To recover the type constructed by the derivation, one must find an ordinary code in the same path component as the given code. By univalence this asks for an ordinary type equivalent to the given cubical one.

We study the graded instance of this question formulated in~\cite[\S1.1]{Peng}. The general conservativity question is recorded in~\cite[Conj.~6.1]{Kraus}. Its precise formulation depends on which formation and computation rules are present.

\subsection{The two calculi}
Use levels~$i\in\mathbb N$, with Russell universes~$\U_i:\U_{i+1}$. A lift of a type has the same terms by a specified natural bijection. Operations have level indices. We use the following pair of theories.

\begin{itemize}
\item The old theory~$H$ is~$I^U$ of Petrowitsch~\cite[Defs.~4.9, 4.19, 4.21, 4.22(2) and Rem.~5.2]{P}. It has strict unit, dependent sums and products with their universal properties, intensional identities with judgmental computation at reflexivity, function extensionality and univalence. We use identity elimination into the same level.
\item The cubical theory~$C$ has the graded unit, sums, products and universes, with the De Morgan dimensions and separate face lattice of Cohen, Coquand, Huber and M\"ortberg~\cite[\S\S3--7, 9]{CCHM}. Dimensions and face restrictions are external context operations. It includes systems and locality, dependent paths with endpoint, $\beta$ and~$\eta$ laws, marked identities with the eliminator and composition of~\cite[\S9.1]{CCHM}, and the gluing equations of~\cite[Fig.~4]{CCHM}. Composition on the specified type formers and universes has the judgmental equations of~\cite[\S\S4--7]{CCHM}, with the pointwise rule for dependent paths. Family and motive arguments are retained.
\end{itemize}
Three conventions will be used throughout. First, universal quantification in a dimension takes a face to a face. Second, both inputs to~$\Glue$ have the same level after any lifts. Third, the term bijection for a lift is natural under dimension substitutions and face restrictions and preserves the chosen composition. We impose no equations identifying a lifted type former with formation on the lifted inputs. Neither signature includes inductive types.

Call a context \emph{pure} if its list consists solely of term declarations. Types, terms and substitutions in pure cubical contexts may use all the cubical rules. Write~$\Sx$ for the category of old contexts and~$\B$ for that of pure cubical contexts. The marked translation of Section~\ref{sec:marked} acts on those ordinary categories before we invert any maps. Localizing at context homotopy equivalences gives the lower arrow and a specified natural equivalence~$\qc J_0\simeq J\qh$ in the square
\begin{equation*}
\begin{tikzcd}[column sep=huge,row sep=large]
 \Sx \arrow[r,"J_0"] \arrow[d,"\qh"'] & \B \arrow[d,"\qc"] \\
 \KH \arrow[r,"J"'] & \KC
\end{tikzcd}
\end{equation*}
Here a homotopy equivalence has an inverse up to identity homotopies of substitutions, using a common universe level for the finite telescopes.

\subsection{Result and method}
Assume~\cite[Assumption~5.17]{P}. The ground Grothendieck universe is contained in a Grothendieck universe with unbounded strongly inaccessible cardinals. We take small syntaxes in the ground universe and enlarge the ambient universe for presheaves. Each inaccessible bound below is chosen above the size of the site and the data that must be classified at that stage.

\begin{theorem}[Graded comparison, cf.~{\cite[Thm.~1.1]{Peng}}]\label{thm:main}
Under these hypotheses the functor $J:\KH\to\KC$ is an equivalence of $\infty$-categories preserving the specified universe families. In particular, for each $\Gamma\vdash_H A$ and $J_0\Gamma\vdash_C t:J_0 A$ there exist
\begin{equation}\label{eq:strong}
 \Gamma\vdash_H u:A,\qquad
 J_0\Gamma\vdash_C p:\Path_{J_0 A}(J_0u,t)\,.
\end{equation}
Every cubical type of level $i$ over $J_0\Gamma$ is equivalent there to the translation of an old type of that level.
\end{theorem}

\paragraph{The role of the site.}
Xuyang Peng~\cite[Thm.~1.1]{Peng} states the same graded comparison in ZFC. We give a different realization under the stronger size assumption above. The extra size hypothesis allows us to choose larger bounds for families while keeping the category of tests fixed. In particular the comparison with syntax will be an ordinary restriction of presheaves. The old contexts and the pure cubical contexts form the two full subcategories of a single ordinary category~$\A$. The only cross arrows are maps~$b\to J_0s$ in~$\B$, regarded as arrows~$b\to s$ in~$\A$. They enforce exactly the compatibility needed for full faithfulness, while leaving all incoming arrows at a cubical context unchanged.

Lemma~\ref{lem:slicetest} tests preservation of dependent products by full faithfulness on slices. Theorem~\ref{prop:collage} gives a general criterion for one translation, and Corollary~\ref{cor:many} treats a family of translations at once. Applied to our syntaxes, the criterion gives a fully faithful embedding~$j$ of~$\KH$ into space-valued presheaves on~$\A$ preserving finite limits and dependent products. In our application the restriction of~$jX$ to~$\B$ is already the mapping presheaf of~$JX$. Thus the realization and its comparison with syntax can use the same De Morgan cubes and the same detection of equivalences by ordered boxes. This replaces the rooted-poset realization and the resolution by finite test complexes in~\cite[\S\S2--3]{Peng}. 

\paragraph{The two inverse laws.}
First we realize a cubical type by a family together with a witness of classification in the embedded old universe. Section~\ref{sec:read} constructs~$P:\KC\to\KH$ with~$PJ\simeq\id$ by initiality of the old localization. Applying~$P$ to a section recovers an old inhabitant. To recover its component, we restrict the realization to the cubical sieve and relate it to syntax by a family whose two projections are equivalences. The correspondence codes of Section~\ref{sec:cor} and the interpretation of Section~\ref{sec:inverse} give~$JP\simeq\id$. The distinction between arbitrary model fibrations and specified composition operations is needed in both steps.

Sections~\ref{sec:marked} and~\ref{sec:tower}--\ref{sec:negative} adapt the marked translation, classification witnesses, correspondence construction, model comparison and counterexamples of Peng~\cite{Peng} to this site and these levels. We use his ordered-box argument in Section~\ref{sec:collage} and give the comparison directly, without invoking his conservativity theorem. Proposition~\ref{prop:criterion} tests strong lifting on singleton families, and Theorem~\ref{thm:morita} compares the localized categories of strict models. Section~\ref{sec:negative} treats the two changes of primitive rules independently, using the same level-polymorphic target in both cases.

\section{Marked paths and syntactic tests}\label{sec:marked}
We need two descriptions of a homotopy. The old eliminator computes judgmentally at reflexivity. A cubical line, on the other hand, can be restricted and filled in extra dimensions. Marking a constant part of a line lets us use both descriptions in the same syntax.

\subsection{Identity elimination and paths}
The interpretation~$J_0$ preserves variables, unit, dependent pairs, dependent functions, universes and lifts. A marked path constructor consists of a path $p:a\leadsto b$ and a face $\psi$ on which it is constantly $a$. Use
\begin{equation*}
 m(p)=(p,\bot),\qquad \mathsf{refl}_a=(\langle i\rangle a,\top)\,.
\end{equation*}
For~$\beta=(p,\psi)$ set~$\beta_i=(\langle j\rangle p(i\wedge j),\psi\vee(i=0))$. This prefix starts at reflexivity and ends at~$\beta$. The constructor equation for an identity motive~$Y$ and reflexivity method~$z$ is
\begin{equation}\label{eq:elim}
 \mathsf J_Y(z,b,\beta)=
 \comp^i Y(p(i),\beta_i)[\psi\mapsto z]\,z\,.
\end{equation}
At reflexivity the tube is full, so the cap is judgmentally~$z$. These are the marked identities of~\cite[\S9.1]{CCHM}. The rule specifies computation on a constructor. An arbitrary identity variable does not supply a mark.

Define~$\epsilon:\Id_A(a,b)\to\Path_A(a,b)$ by identity elimination with the constant path at reflexivity. To compare~$\epsilon(p,\psi)$ with~$p$, use the line of types
\begin{equation*}
  i\longmapsto\Path_{\Path_A(a,p(i))}
      \big(\epsilon(\beta_i),\langle j\rangle p(i\wedge j)\big)\,.
\end{equation*}
At zero take the constant comparison and transport it to one. This proves~$\epsilon m\simeq\id$. For~$m\epsilon\simeq\id$ use identity induction. At reflexivity let the mark on the constant path vary by~$(i=1)$.

By identity induction, pointwise application of identities commutes up to homotopy with~$\epsilon$ and pointwise application of paths. The latter has inverse~$h\mapsto\langle i\rangle\lambda x.h(x)(i)$ by the two~$\eta$ laws. The pointwise maps~$m$ and~$\epsilon$ give inverse maps on the families of output paths and identities, with homotopies assembled by path abstraction. This proves function extensionality for marked identities, converting the inverse laws back by~$m$.

For each function one can now pass between the old left and right inverse data and the path formulation by contractible fibers. The two inverse laws of~\cite[Def.~2.2]{P} are identities of functions. Use function extensionality to express them pointwise. Convert these laws by~$m$ or~$\epsilon$, use the equivalence between bi-invertibility and contractible fibers, and use propositionality of the witnesses to compare the composites~\cite[Ch.~4]{HoTT}. For univalence consider the composite
\begin{equation*}
 \Path_{\U_i}(A,B)\xrightarrow{m}\Id_{\U_i}(A,B)
 \xrightarrow{\mathsf{idtoeqv}}\uparrow\!\Eqv_{\Id}(A,B)
 \longrightarrow\uparrow\!\Eqv_{\Path}(A,B)\,.
\end{equation*}
For fixed~$A$ the total space on the left, summed over~$B$, contracts by the path singleton contraction. The one on the right contracts by cubical univalence~\cite[Cor.~11]{CCHM}. The induced map between these contractible spaces lies over the identity of~$\U_i$, so its maps on fibers are equivalences. The two outside arrows are equivalences, so the middle one is as well. In this display low types of equivalences are lifted to the level of the universe paths. Evaluation in a fresh dimension followed by reabstraction lifts a low path. These choices specify the interpretation of the two old axioms.

\subsection{Localization and sections}
We call a functor \emph{logical} if it preserves finite limits and dependent products. We state preservation of the designated univalent families~$u_i:\widetilde U_i\to U_i$ separately. A tower is exhaustive if every arrow is a pullback of one of its families up to equivalence. Write~$\Sp$ for spaces, $\PP(D)=\Fun(D^\op,\Sp)$ and~$\yo_D$ for Yoneda.
\begin{lemma}\label{lem:syntax}
The localizations $\KH,\KC$ are locally cartesian closed with exhaustive towers of univalent families. The functor $J$ is logical and $Ju_i^H\simeq u_i^C$. In either syntax $D=\Sx,\B$, with localization $Q:D\to K$, the following hold.
\begin{enumerate}
\item The functor $D/d\to K/Qd$ is a localization, and components of sections of a display in the localized slice are represented by literal sections, modulo fiberwise homotopy.
\item The functor $\yo'_D:K\to\PP(D)$, given by restriction of Yoneda along $Q$, is fully faithful and logical.
\end{enumerate}
\end{lemma}
\begin{proof}
We use the argument of~\cite[Prop.~5.3 and Thm.~5.4]{P} for the old syntax and for the old reduct of pure cubical syntax, with the level convention of~\cite[Lem.~1.2]{Peng}. Work first at a fixed level~$n$, in the full subcategory on contexts isomorphic to closed types of that level. A finite telescope with declarations of levels at most~$n$ packs into one type by lifts, unit and dependent pairs. Equivalently one can use the full subcategory of lists of term declarations all at level~$n$. Its inclusion is an equivalence because every object of the stage is isomorphic to a one-term list. This equivalence preserves and reflects fibrations and homotopy equivalences, so the slice calculations can be made in the contextual presentation. The natural term bijections for lifts identify the corresponding context extensions. Take as fibrations the maps isomorphic to displays at level~$n$. The lifting of reflexivity against such displays uses identity elimination at level~$n$ alone. Pullbacks of displays and products between displays compute their derived counterparts. Mapping path factorization presents any arrow up to equivalence by a display. The marked translation preserves these constructions and the universal displays whenever the level accommodates them. The maps~$m,\epsilon$ identify the two notions of homotopy equivalence on pure cubical contexts.

For clarity, one can compare identity witnesses at successive levels without a rule eliminating low identities into a higher universe. A low contractible type is identified with low unit by univalence. Eliminate this identity of codes at the next level with motive~$T\mapsto\mathsf{isContr}(\uparrow T)$. Lifted unit has a unique term in every context. Apply the result to the singleton~$\sum_{y:A}\Id_A(x,y)$, connect~$(x,\mathsf{refl})$ to~$(y,p)$ in its lift and apply the first projection. This raises the path. Conversely, high identity elimination with motive the lifted low identity type lowers a path~\cite[Lem.~1.2]{Peng}.

At this same stage all contexts are fibrant. Write $D_n$ for the stage and $Q_n:D_n\to K_n$ for its localization. Thus~\cite[Cor.~7.6.13]{Cis} identifies the localization of the entire slice~$D_n/d$ with~$K_n/Q_n d$. By~\cite[Thm.~7.5.18]{Cis} the fibrant objects of this slice, namely the displays up to isomorphism, give the same localization. In that category every acyclic fibration admits a section. Its homotopy category consequently has literal maps modulo fiberwise homotopy~\cite[Thm.~2.13 and Lems.~2.14--2.15]{KL}. Apply this to maps out of the identity display of~$d$.

Now pass to the union. Increasing~$n$ preserves the display pullbacks and the products up to canonical isomorphism by the natural term bijections. It preserves and reflects homotopy equivalences by the preceding comparison of identities. Each finite diagram of strict maps and each witness of homotopy lies in some stage. By the mapping-out property, localization of the union is the filtered colimit of the localizations. The same argument applies to the ordinary slices over~$d$, starting at a stage containing~$d$. Filtered colimits of spaces commute with finite limits, so the comparison from the colimit of the localized slices to~$K/Qd$ is fully faithful. It is essentially surjective because each arrow to~$Qd$ is represented at some stage. This proves the slice and section assertions at the union. The mapping-space tests for finite limits and dependent products pass to this colimit in the same way.

Reflexivity becomes an equivalence, so the identity display represents the relative diagonal. The univalence term therefore identifies the diagonal of each universe with its family of equivalences. Every arrow is equivalent to a display, which is classified at some level. These observations give the two exhaustive towers and prove the claims about~$J$.

Restriction along a localization is fully faithful on presheaves, so~$\yo'_D$ is fully faithful. For dependent products apply Lemma~\ref{lem:slicetest} below to the slice localizations just proved.
\end{proof}

\begin{lemma}[Slice test]\label{lem:slicetest}
Let~$Q:D\to K$ be any functor from a small ordinary category to a small locally cartesian closed $\infty$-category. The functor
\[
 N:K\to\PP(D),\qquad N(X)(d)=\Map_K(Qd,X)
\]
is logical if and only if for each~$d$ the analogous functor
$N_d:K/Qd\to\PP(D/d)$ induced by~$D/d\to K/Qd$ is fully faithful.
\end{lemma}
\begin{proof}
Finite limits are pointwise. Under~$\PP(D/d)\simeq\PP(D)_{/\yo_D d}$, the functor~$N_d$ applies~$N$ over~$N(Qd)$ and then pulls back along the point~$\yo_D d\to N(Qd)$ corresponding to the identity. If~$N$ is logical, this construction preserves internal homs in the slice. For~$A,B$ over~$Qd$ we obtain
\[
 \Map_{\PP(D/d)}(N_d A,N_d B)
 \simeq \Map_{\PP(D/d)}(1,N_d(B^A))
 \simeq \Map_{K/Qd}(1,B^A).
\]
The last equivalence is evaluation at~$\id_d$. By adjunction this identifies the map induced by~$N_d$ with an equivalence.

Conversely, consider~$V\to Y\to X$ and a point~$a:Qd\to X$. To test the dependent product at this point, form~$A=a^*Y$ and~$B=a^*V$ over~$Qd$. Before applying~$N$ the test asks for sections of~$B\to A$. After applying~$N$ it asks for sections of~$N_d B\to N_d A$. In each case this space is the fiber of the map on mapping spaces out of the domain of the section, taken over its identity. Full faithfulness gives the same fiber. Such points test every component of the comparison.
\end{proof}

In particular each slice localization in Lemma~\ref{lem:syntax} gives the required full faithfulness by restriction of Yoneda. In Section~\ref{sec:collage} we will use more of the localization property, since one of the presheaves there need not be representable.

\begin{lemma}[Rigidity of the old localization]\label{lem:rigid}
A logical endofunctor of $\KH$ preserving the universal families is naturally equivalent to the identity.
\end{lemma}
\begin{proof}
The old syntax is the initial strict model, freely generated by the empty list of declarations~\cite[Def.~5.1 and Rem.~5.2]{P}. Let~$\tau^*$ denote restriction from the strict to the weak theory in~\cite{P}, and~$\gamma_!$ the left adjoint imposing extensionality there. By~\cite[Cor.~5.25]{P}, $\tau^*$ preserves the initial object under the stated size hypothesis. The left adjoint~$\gamma_!$ preserves it as well. The equivalence in~\cite[Thm.~4.32]{P} takes the resulting initial object to~$\KH$ with its tower by~\cite[Thm.~5.4(3)]{P}. A logical endofunctor carrying each universal arrow to an equivalent arrow lifts to a morphism of these objects by~\cite[Prop.~3.5]{P}. Its space of choices of marking is contractible, as is the endomorphism space of the initial object. Forgetting the marking gives the assertion.
\end{proof}

\subsection{Testing cubical syntax}
Let $\D$ be the category with arrows $n\to m$ given by $m$ De Morgan expressions in $n$ names modulo the free De Morgan algebra. We use the wide subcategory $\bx$ of ordered boxes with faces, degeneracies and adjacent connections of both kinds. It has no exchanges, reversals or diagonals. The inclusion is faithful since the two-element lattice detects identities between positive lattice terms. Write $|-|$ for the space of an ordered cubical set. We use the Grothendieck model of ordered boxes, with monomorphisms generated by boundaries and Kan fibrations characterized by open boxes~\cite[Lem.~1.32 and Thms.~1.34, 6.26]{DKLS}.

For a possibly impure context $\Delta$ define
\begin{equation*}
 T_C\Delta(b,n)=\Sub_C(b,i_1:\I,\ldots,i_n:\I\,;\Delta)
 \qquad (b\in\B)\,.
\end{equation*}
This is restriction of representables to tests. We also use $T_C$ for the same restriction on presheaves of judgments. If $\Delta$ is pure the formula gives mapping boxes.

\begin{lemma}[Syntactic test, cf.~{\cite[Prop.~3.1]{Peng}}]\label{lem:tests}
A projection adjoining a term variable over any context, and any composite of such projections up to isomorphism, goes to a pointwise Kan fibration on ordered boxes. For pure contexts there is a natural equivalence
\begin{equation*}
 |T_C\Delta(b,-)|\simeq\Map_{\KC}(\qc b,\qc\Delta)
\end{equation*}
sending vertices to the indicated substitutions.
\end{lemma}
\begin{proof}
An open box is a bottom and a tube. Exchange and, if necessary, reverse a dimension, fill using composition, and substitute back. This works in each successive term fiber of a telescope. The restriction to term projections matters. The inclusion of the zero face in~$\I$ cannot lift the one-dimensional box with initial vertex zero over the generic line. It gives Kan fibrations, so display pullbacks become homotopy pullbacks. Homotopies of context maps give homotopies of tests by placing a new coordinate first, using the ordered Day cylinder. Thus the space-valued tests descend along localization.

Fix~$b$. On the category of displays over~$b$ let~$S_b$ be the space of ordered boxes of sections. A homotopy in the slice gives a homotopy of these boxes. Terminal objects and pullbacks along fibrations are preserved after localization, by the preceding lifting argument. These compute finite limits because any map can first be factored through a fibration. The identity section yields a Yoneda map
\begin{equation*}
 \Map_{\KC/\qc b}(\id_{\qc b},\qc E)\longrightarrow S_b(E)
\end{equation*}
for a display~$E\to b$. It is bijective on components by Lemma~\ref{lem:syntax}, since edges in the section boxes are fiberwise homotopies. Both functors preserve finite limits. At a strict section~$s$ the loop of the comparison is therefore the comparison at the pullback of~$s$ against itself in the localized slice. Applying the component argument to each iterated loop proves equivalence at all basepoints.

Take the constant family~$b\times\Delta\to b$. To see naturality in both variables, send an ordinary substitution to its vertex. The resulting map out of~$\yo_{\B}\Delta$ factors through the localized representable by left Kan extension along~$\qc^\op$, since the targets invert homotopy equivalences in~$b$. This extension of a representable is representable by Yoneda. At fixed~$b$ the comparison agrees with the preceding one, as both natural maps in~$\Delta$ are induced by the identity vertex at~$b$.
\end{proof}

\section{A common site for the two interpretations}\label{sec:collage}
We want a fully faithful copy of~$\KH$ whose values at cubical contexts test the image under~$J$. Restriction just to cubical contexts could lose information before we know that~$J$ is fully faithful. We retain the old contexts as well, and let the maps between the two kinds of tests record the comparison.

\subsection{A criterion for the collage}
In this subsection only, let~$\qh:\Sx\to\KH$ and~$\qc:\B\to\KC$ be arbitrary localizations of small ordinary categories with locally cartesian closed targets. Assume that~$\Sx/s\to\KH/\qh s$ and~$\B/b\to\KC/\qc b$ are localizations for all~$s,b$. Suppose~$J_0:\Sx\to\B$ and~$J:\KH\to\KC$ come with a natural equivalence~$\qc J_0\simeq J\qh$. No preservation property of~$J$ is assumed yet. By restriction along the localizations and Lemma~\ref{lem:slicetest}, the two restricted Yoneda functors are fully faithful and logical.

Take the ordinary collage $\A$ of $J_0$, with the two full subcategories $\Sx,\B$, and cross homs
\begin{equation*}
 \A(b,s)=\B(b,J_0s),\qquad \A(s,b)=\varnothing
 \quad(s\in\Sx,\ b\in\B)\,.
\end{equation*}
Composition uses $J_0$ on the old side. A space-valued presheaf on $\A$ is a triple
\begin{equation*}
 (X_S,X_B,\alpha:X_S\longrightarrow J_0^*X_B)\,.
\end{equation*}
This is a lax pullback description. A morphism of triples includes a homotopy relating its two composites. It follows, for example, by viewing $\A^\op$ as the Grothendieck construction over the walking arrow with transition $J_0^\op$. A functor out restricts to two functors and a transformation on the distinguished cross arrows. Every cross arrow factors through such an arrow, giving the inverse description by the universal property of this construction.

For $X\in\KH$ set
\begin{equation}\label{eq:i}
 jX=(\yo'_{\Sx}X,\ \yo'_{\B}JX,\ \alpha_X)
\end{equation}
where~$\alpha_X$ applies~$J$ to maps out of~$\qh s$. Write~$r$ for restriction to~$\B$.

\begin{theorem}[Collage criterion]\label{prop:collage}
The functor~$j:\KH\to\PP(\A)$ is fully faithful. The inclusion~$\B\subset\A$ is a sieve and~$rj\simeq\yo'_{\B}J$. Moreover,
\begin{enumerate}[label=\textup{(\roman*)},nosep]
 \item $j$ preserves finite limits if and only if~$J$ does,
 \item $j$ is logical if and only if~$J$ is logical.
\end{enumerate}
\end{theorem}
\begin{proof}
For a triple~$Z=(Z_S,Z_B,\alpha_Z)$ the compatibility along the cross arrows gives the homotopy pullback
\begin{equation}\label{eq:map}
\begin{tikzcd}[row sep=large,column sep=huge]
 \Map(Z,jW) \arrow[r] \arrow[d] &
 \Map(Z_B,\yo'_{\B}JW) \arrow[d,"{\alpha_Z^* J_0^*}"] \\
 \Map(Z_S,\yo'_{\Sx}W) \arrow[r,"{(\alpha_W)_*}"'] &
 \Map(Z_S,J_0^*\yo'_{\B}JW).
\end{tikzcd}
\end{equation}
The right edge restricts a map and then precomposes with~$\alpha_Z$. For~$Z=jX$ its source is~$\Map_{\KC}(JX,JW)$ by Yoneda. Its target is the same space, since~$J_0^*\yo'_{\B}JW$ is the restriction along~$\qh$ of the presheaf~$\Map_{\KC}(J(-),JW)$ on~$\KH$. Both identifications evaluate at the identity, and the right edge becomes the identity. The left edge is therefore an equivalence. Its target is~$\Map_{\KH}(X,W)$, proving full faithfulness.

Every arrow with target in~$\B$ has source in~$\B$, and~$rj\simeq\yo'_{\B}J$ by construction. The sieve condition makes~$r$ logical. At~$b$ the formula for a dependent product uses only the slice~$\A/b=\B/b$. Hence preservation by~$j$ implies the corresponding property for~$J$, since~$\yo'_{\B}$ is logical and reflects equivalences. Conversely, finite limits are pointwise, so left exactness of~$J$ suffices for left exactness of~$j$.

Now assume that~$J$ is logical. For dependent products take $V\to Y\to X$ in $\KH$. Test the canonical comparison from $j(\Pi_{Y/X} V)$ to $\Pi_{jY/jX} jV$ over a point of $jX$ with domain a representable. For $\yo_{\A} b$ the test is entirely on $\B$, since there are no arrows from $\Sx$ into $\B$. The comparison there is invertible by logicality of~$\yo^\prime_{\B}J$.

For $\yo_{\A}s\to jX$ corresponding to $a:\qh s\to X$ set $Z=\yo_{\A}s\times_{jX}jY$ and $D=\qh s\times_XY$. The two restrictions of $Z$ are
\begin{equation*}
 \yo_{\Sx}s\times_{\yo'_{\Sx}X}\yo'_{\Sx}Y,\qquad
 \yo_{\B}(J_0s)\times_{\yo'_{\B}JX}\yo'_{\B}JY\,.
\end{equation*}
Compute~\eqref{eq:map} over the indicated map $Z\to jY$ with $W=V$. We obtain the pullback
\begin{equation*}
 \Map_{\KH/Y}(D,V)
 \mathop{\times}_{\Map_{\KC/JY}(JD,JV)}
 \Map_{\KC/JY}(J\qh s\times_{JX}JY,JV)\,.
\end{equation*}
To justify the middle term, regard $Z_S$ over $\yo_{\Sx}s$ as a presheaf on $\Sx/s$. It is the restricted representable of $D\to\qh s$. Pull the target back over the same representable. The resulting target is the restriction of the functor on $\KH/\qh s$ obtained by evaluating $\Map_{\KC}(J(-),JV)$ on the domain of a slice object. Fully faithful restriction along the slice localization and Yoneda give $\Map_{\KC}(JD,JV)$. Taking the fiber over the map to $JY$ gives the displayed term. The two outside terms follow by the same slice calculation. The right-hand map is precomposition by the pullback comparison $JD\to J\qh s\times_{JX}JY$, an equivalence. Thus the result is the left-hand space, which tests the dependent product in $\KH$. All maps used arise from evaluation. This proves logicality.
\end{proof}

The cancellation in~\eqref{eq:map} explains the use of the cross arrows. For the disjoint union of the two sites, the space of maps between the proposed images would be a product, with an independent map on the cubical side. The cross arrows force that map to be the image of the old one. The same cancellation works over each old representable because~$J$ preserves the pullback defining~$D$.

\paragraph{Why finite limits alone do not suffice.}
Take both localizations to be identities. Let~$\KC$ be finite sets and~$\KH$ the category of arrows of finite sets, using small representatives. Let~$J$ be evaluation at the source. It preserves finite limits. For the arrows~$X=(\varnothing\to 1)$ and~$Y=(1\to 2)$, however,
\[
 J(Y^X)\cong\operatorname{Hom}_{\KH}(X,Y)\cong 2,\qquad
 (JY)^{JX}\cong 1.
\]
Indeed evaluation at the source is represented by the terminal arrow~$(1\to 1)$. Thus the embedding of Theorem~\ref{prop:collage} preserves finite limits in this example and already fails to preserve this exponential.

\begin{corollary}\label{cor:many}
Given a small family of diagrams as above with common source~$\Sx$ and common localization~$\qh$, a single ordinary site admits a fully faithful embedding of~$\KH$ into its space-valued presheaves whose restrictions to the target sieves are~$\yo'_{\B_\lambda}J_\lambda$. This embedding is logical exactly when every~$J_\lambda$ is logical.
\end{corollary}
\begin{proof}
Adjoin all the~$\B_\lambda$ with the indicated cross arrows and no arrows between distinct targets. In~\eqref{eq:map} replace the two spaces in the right column by their products over~$\lambda$. For full faithfulness the map between these products is a product of equivalences. The same holds for the slice calculation when every~$J_\lambda$ is logical. The converse follows by restricting to each sieve.
\end{proof}

Return to the two syntaxes. Lemma~\ref{lem:syntax} verifies exactly the hypotheses of Theorem~\ref{prop:collage}. We next give the set-valued model in which the restriction to the cubical sieve can be performed before localization.

\subsection{Detection by ordered boxes}
For an ordinary small category $A$ put $\Q_A=\widehat{A\times\D}$, where the hat denotes set-valued presheaves. Call a map \emph{pointwise Kan} if its restriction to ordered cubes at each $a$ is a Kan fibration. Call it a weak equivalence if all these restrictions are weak equivalences of ordered cubical sets. Write $[-]$ for passage to the resulting $\infty$-category.

\begin{lemma}[Ordered-box detection, cf.~{\cite[Prop.~3.2]{Peng}}]\label{lem:model}
There is a right proper cartesian model structure on $\Q_A$ with the indicated weak equivalences and all monos as cofibrations. Its localization presents $\PP(A)$. Model fibrations are pointwise Kan. Pullback along a pointwise Kan map preserves weak equivalences and computes derived pullbacks. A weak equivalence between pointwise Kan families over a common base remains so after arbitrary base change. Dependent product along a pointwise Kan map takes model fibrations to model fibrations and computes the derived product on them.
\end{lemma}
\begin{proof}
Write $F\dashv R\dashv S$ for left extension, restriction to ordered boxes and right extension. First suppress $A$. The left extension sends an ordered cube to a De Morgan representable and its boundary to the union of its endpoint faces. Indeed intersections of these faces are the specified subcubes or empty. For a mono $K\hookrightarrow L$ the relative unit
\begin{equation}\label{eq:unit}
 RF K\amalg_K L\longrightarrow RF L
\end{equation}
is a trivial mono. For a generating boundary the two pieces intersect in the ordinary boundary, since an ordered word with a constant output factors through that face. The unit on a representable is a weak equivalence, since the restricted De Morgan cube contracts by $(r,\vec u)\mapsto(r\wedge u_j)_j$ using the ordered Day cylinder. For the induction, the unit on the empty boundary is the identity. The unit on a boundary of positive dimension is a composite of pushouts of the relative units for its lower-dimensional cells. The pushout and two-out-of-three give the induction. The class of monos satisfying~\eqref{eq:unit} is closed under pushouts, transfinite composites and retracts by the relative cell filtration, since $RF$ preserves colimits.

In particular~$K\to RF K$ is a weak equivalence for every~$K$ by taking the source of the mono to be empty. Thus~$RF$ preserves weak equivalences. It preserves monos by boundary generation. Restore~$A$ and put the injective model structure on diagrams of ordered cubical sets indexed by~$A^\op$. The functor~$RF$ operates objectwise and is left Quillen. This diagram category is combinatorial and~$\Q_A$ is locally presentable, so~\cite[Prop.~8.2]{Sh} gives the injective transfer along~$R$. The inclusion of indexing categories is bijective on objects, so~$R$ detects monos. Transferred fibrations restrict to injective fibrations and in particular are pointwise Kan.

For an injectively fibrant~$W$, transposing a lifting problem against~$RSW\to W$ gives an extension problem for~$W$ along~\eqref{eq:unit}. The relative unit is an objectwise trivial mono, so the counit is a trivial fibration. All objects are cofibrant and~$R$ detects weak equivalences. This proves that~$R\dashv S$ is a Quillen equivalence. Objectwise triangulation and the comparison for simplicial diagrams identify the localization with~$\PP(A)$~\cite[Thm.~6.26]{DKLS},~\cite[Prop.~4.2.4.4]{HTT}.

Ordered boxes with both connections form a strict test category with the Grothendieck model structure~\cite[Prop.~1.35]{DKLS}. The test model is proper~\cite[\S1.2]{CisTest}, and strictness gives stability of weak equivalences under cartesian products. For a trivial mono~$i$ and a mono~$k$, the map~$i\times\operatorname{cod}(k)$ factors as a pushout of~$i\times\operatorname{dom}(k)$ followed by~$i\mathbin{\bx} k$. Both products are trivial monos, hence so is the pushout product. Restriction preserves products, pullbacks and pushouts. Thus the cartesian axiom transfers, and the claimed base-change assertions follow from objectwise right properness and the slice model structures. In particular both ordinary pullbacks of a weak equivalence between pointwise Kan families compute their derived pullbacks, so the resulting map is an equivalence. Pullback along a pointwise Kan map preserves monos and trivial monos. Its right adjoint gives the dependent-product assertion.
\end{proof}

We use the lemma with $A=\A$ and $A=\B$. Since $\B$ is a sieve, restriction $r:\Q_{\A}\to\Q_{\B}$ preserves limits, slice products and exponentials, using the identical categories of incoming arrows at each retained object. It preserves the subobject classifier there. The left adjoint is extension by the empty presheaf off the sieve, hence preserves monos and weak equivalences. Thus $r$ preserves model fibrations. With the standard descriptions by sections over representables the identifications of values on the sieve are literal. In particular the single restriction $r$ realizes~\eqref{eq:i} without a choice of representatives for the substitutions of the test category.

\section{Realizing the marked tower}\label{sec:tower}
We adapt the classification argument of~\cite[\S\S2.5, 2.7--2.9]{Peng}. A universe of all small cubical families would not by itself supply readback. A code must also identify its family, up to equivalence, with a fiber of the old universe. We first construct a way to extend that identification without changing an already chosen code on a face.

Work in~$\Q_A$ for either index category. The interval~$\I$ is the one-dimensional De Morgan representable, constant in~$A$. Products with~$\I$ send a representable to the representable obtained by adjoining a coordinate. Thus~$(-)^\I$ is precomposition and has a right adjoint~$\nabla$. Both endpoint inclusions are trivial monos by the connection contractions.

We distinguish the presheaf~$\F$ generated by endpoint assertions from the full subobject classifier~$\Omega$. A face formula determines a subobject by its extent, giving~$\F\hookrightarrow\Omega$. This map is injective because a consistent conjunction of endpoints belongs to the extent exactly when the corresponding coordinate face factors through it. Such faces detect the irredundant normal form. The endpoint laws for De Morgan words hold on these extents. For example, $r\vee s=1$ implies~$r=1$ or~$s=1$, by evaluation at the all-zero assignment of the free signed generators. The dual argument handles meets at zero.

Syntactic faces always use~$\F$. For auxiliary filling and classification we allow any mono, writing~$[\phi]$ for the extent of its predicate. For a subobject of~$X\times\I$, an element of~$X$ at a representable belongs to its universal quantification precisely when its extension by the generic extra coordinate lies in that subobject. Consequently this quantification preserves finite unions, fixes old faces and sends the two new endpoint faces to the empty face. On~$\F$ it is exactly the syntactic quantifier.

\subsection{Two lifting properties}
In this section composition is defined for every predicate in~$\Omega$. For a family~$A(i)$ over a line, a box consists of a face~$\phi$ independent of~$i$, a partial section~$u(i)$ on~$\phi$, and a bottom~$a_0:A(0)$ agreeing with~$u(0)$ there. A \emph{composition} chooses a cap~$\comp^i A[\phi\mapsto u]\,a_0:A(1)$ restricting to~$u(1)$, naturally in the parameters. A map has \emph{filling} if it lifts against $\delta_e\mathbin{\bx} k$ for both endpoints $\delta_e$ and every mono $k$, where $\mathbin{\bx}$ denotes pushout product. Model fibrations have filling by Lemma~\ref{lem:model}. Filling yields a uniform composition by lifting once on the universal object of such boxes. Conversely a cap gives a filler by
\begin{equation}\label{eq:fill}
 \fillop(i)=\comp^k A(i\wedge k)
 [\phi\mapsto u(i\wedge k),\ (i=0)\mapsto a_0]\,a_0 \,.
\end{equation}
At~$i=0$ the added face is full, and at~$i=1$ it disappears, recovering the chosen cap. Reversal supplies the other endpoint.

\begin{lemma}[Correction along a tube]\label{lem:correct}
Suppose $p:E\to X$ has filling and is a fiberwise $\I$-homotopy retract of a model fibration $q:Z\to X$. Then $p$ is a model fibration.
\end{lemma}
\begin{proof}
Choose maps~$f:E\to Z$, $g:Z\to E$ over~$X$ and an interval homotopy from~$gf$ to~$\id_E$ over~$X$. For a trivial mono~$D\hookrightarrow B$ over~$X$ and~$u:D\to E$, the first lift below gives~$v$. The second lift corrects~$gv$ on~$D$.
\[
\begin{tikzcd}[row sep=large,column sep=large]
 D\arrow[d,hook,"\sim"'] \arrow[r,"fu"] & Z\arrow[d,"q"]\\
 B\arrow[r]\arrow[ur,dashed,"v" description] & X
\end{tikzcd}
\qquad
\begin{tikzcd}[row sep=large,column sep=large]
 (D\times\I)\cup(B\times\{0\})\arrow[r]\arrow[d,hook] & E\arrow[d,"p"]\\
 B\times\I\arrow[r]\arrow[ur,dashed] & X .
\end{tikzcd}
\]
On the cylinder over~$D$ the top map is the given homotopy evaluated at~$u$, and at time zero it is~$gv$. These prescriptions agree since~$v|_D=fu$. The second lift uses filling. Its value at time one is a literal extension of~$u$.
\end{proof}

We shall use the correction lemma whenever a family is constructed with a cap and only later compared with a fibrant family. For model fibrations over $X$, ordinary $\Sigma,\Pi$ and the interval path object with fixed endpoints compute their derived counterparts. For paths use the pushout product with $\partial\I\to\I$ and contraction of $\I$. Thus the usual family $\isEq(f)$ of proofs that the homotopy fibers are contractible represents the equivalence predicate in the localized slice. It is a trivial fibration over $X$ when $f$ is an equivalence there. For a nonfibrant base one may first factor its map to the terminal object by a trivial mono and a fibration. The resulting slice adjunction is a Quillen equivalence by right properness. In particular the slice model presents the slice of the localization. A section of this predicate gives actual inverse functions and interval homotopies by evaluation of the centers and contractions.

\subsection{Gluing with all subobjects}
We record the extension calculation of~\cite[\S6]{CCHM} and~\cite[Lem.~2.10]{Peng} in the model of Lemma~\ref{lem:model}. Let $k:D\hookrightarrow X$, let $A_0\to X$ and $T\to D$ be model fibrations with composition, and let $f:T\to k^*A_0$ be an equivalence with specified witness. Put
\begin{equation}\label{eq:glue}
 G=A_0\times_{\Pi_k k^*A_0}\Pi_k T\,.
\end{equation}
A section is a pair $(a,t)$ with $a|_D=f t$. Restriction to $D$ identifies $G$ with $T$.

We spell out the cap, since its equations must also hold for the comparison of interpretations. Along a given line write~$A(i)$ for the base family~$A_0$ pulled back to that line. Write~$\phi(i)$ for the gluing face and~$\chi$ for the tube face. Let~$b(i)$ and~$b_0$ be the given tube and bottom, with ungluings~$a(i)$ and~$a_0$. Set
\begin{equation*}
 \delta=\forall i.\phi(i)\,,\qquad
 a'_1=\comp^i A[\chi\mapsto a]\,a_0\,.
\end{equation*}
On~$\delta$ the local family is defined along the entire line. There set~$v(i)=\fillop^i T[\chi\mapsto b]\,b_0$ and~$t'_1=v(1)$. The comparison from~$a'_1$ to~$f_1t'_1$ is
\begin{equation*}
 \omega=\langle j\rangle\comp^i A
     [\chi\mapsto a(i),\ (j=1)\mapsto f_i v(i)]\,a_0\,.
\end{equation*}
On~$\chi$ this path is constant. Over~$\phi(1)$ the fiber~$\sum_{t:T(1)}\Path(a'_1,f_1t)$ is contractible. Its partial values~$(t'_1,\omega)$ on~$\delta$ and~$(b(1),\langle j\rangle a'_1)$ on~$\chi$ agree on the overlap. Extend them to~$(t_1,\alpha)$ by composing from the center along the contractions. The corrected base and the cap are
\begin{equation}\label{eq:gcap}
 a_1=\comp^j A(1)[\phi(1)\mapsto\alpha(j),\ \chi\mapsto a(1)]\,a'_1\,,
 \qquad b_1=\glue[\phi(1)\mapsto t_1]\,a_1\,.
\end{equation}
The two prescribed values of the fiber force the tube equation and the local composition on a full gluing face. These steps are the operations of~\cite[\S\S5--6.2]{CCHM}.

\begin{lemma}\label{lem:glue}
The projection $G\to A_0$ is a fiberwise interval homotopy equivalence over $X$ and $G\to X$ is a model fibration. The proof of equivalence can be chosen with the specified boundary witness.
\end{lemma}
\begin{proof}
Replace $f$ in~\eqref{eq:glue} by the mapping path projection~$P_f=\{(t,a,p:f(t)\leadsto a)\}\to k^*A_0$. The path here is oriented opposite to~$\alpha$, using reversal. This projection is a model fibration by endpoint evaluation. Its composite with the constant-path inclusion is~$f$, and the inclusion is an equivalence by contraction of the free endpoint. Thus the projection is an equivalence. The resulting object $L\to A_0$ is a trivial fibration since $k^*$ preserves monos. The inclusion $G\to L$ inserts constant paths. On $L$ start at the base value and fill backwards along $p$ on $D$. Call the filling $a(u)$, so $a(u)|_D=p(\neg u)$. The endpoint and $t$ give $L\to G$. On $G$ this homotopy stays fixed on $D$, hence gives a homotopy of pairs. On $L$ pair $a(u)$ with $t$ and the path $v\mapsto p(v\wedge\neg u)$, giving the other homotopy. A trivial fibration has a section and an interval contraction to that section by lifting against both endpoints. This proves the first claim. Since~$A_0\to X$ is a model fibration and~$G$ has the cap~\eqref{eq:gcap}, Lemma~\ref{lem:correct} applies to~$G\to X$. Finally the equivalence-proof family is now a trivial fibration, so its prescribed section on $D$ extends.
\end{proof}

\subsection{Codes with a witness of classification}
Take an inaccessible $\kappa$ above the size of the site. Use the ordinary classifier $V_\kappa$ whose elements at $d$ are presheaves on the slice at $d$ with values in sets of rank $<\kappa$, decoded by value at $\id_d$. It classifies maps with fibers of size $<\kappa$ up to chosen isomorphism. For a prescribed classifying square on a subobject, retain there both the chosen sets and the fiber bijections. Elsewhere choose representatives and bijections, and conjugate the restriction maps. This preserves the full given square. Smallness is stable under composition, slice products along small maps and the required finite limits. Indeed over a representable there are fewer than $\kappa$ elements of a small family, by regularity. Possible sections are then bounded by a power of cardinals below $\kappa$, by the strong limit property.

For the generic family on $V_\kappa$ form $B\to V_\kappa^\I$ whose fiber consists of outputs for each box above the line, required to agree with the tube at the endpoint. The object of inputs consists of a predicate, a partial section along the line and a compatible bottom. Take the product of the allowed cap values over those inputs, using pullbacks and equalizers to impose the equations. Then
\begin{equation*}
 V^c=V_\kappa\times_{\nabla(V_\kappa^\I)}\nabla B
\end{equation*}
classifies the additional choice of uniform composition. The map from~$V_\kappa$ into the base of this pullback is the adjunction unit. The formula follows by transposing a map $X^\I\to B$ over $V_\kappa^\I$ by $(-)^\I\dashv\nabla$, as in~\cite[Thm.~5.2]{LOPS}. Transport of composition along a classifying isomorphism preserves the relative classification property. Write $D(T)$ for decoding. We do not require $V^c$ to be model fibrant.

Fix a small model fibration $p:Z\to Y$ with a chosen composition. Set
\begin{equation}\label{eq:w}
 W(p)=\sum_{y:Y}\sum_{T:V^c}\Eqv(D(T),Z_y)\,.
\end{equation}
The last predicate here is defined by actual dependent functions, pairs and interval paths, using the contractible-fibers formula. It makes sense for families with filling. A code thus remembers a strictly presented family as well as a comparison to the chosen universe. By a structured classification of~$F\to X$ we mean a map~$X\to W(p)$ and an isomorphism of~$F$ with the pulled-back decoding that transports the prescribed composition. If~$a:X\to W(p)$ is this code and~$y$ its first coordinate, the two comparisons have different roles. Write~$\widetilde W(p)$ for the total space of the decoding. We have
\[
\begin{tikzcd}[column sep=large,row sep=large]
 F\arrow[d]\arrow[r] & \widetilde W(p)\arrow[d,"d"]\arrow[r,"\simeq_{\mathrm{fib}}"] &
 W(p)\times_Y Z\arrow[d]\arrow[r]& Z\arrow[d,"p"]\\
 X\arrow[r,"a"'] & W(p)\arrow[r,equal] & W(p)\arrow[r] & Y .
\end{tikzcd}
\]
The outer two small squares are literal pullbacks. The middle comparison is a fiberwise homotopy equivalence. Thus a term is read by the left square, while the comparison with~$y^*p$ uses the middle arrow.

\begin{proposition}[Relative classification]\label{prop:class}
The map~$W(p)\to Y$ is a trivial fibration. Its decoding~$d$ is a small model fibration fiberwise equivalent to the pullback of~$p$. Suppose in addition that~$Y$ is fibrant and~$F\to X$ is a small model fibration with composition. Each component of the space of derived cartesian squares from~$F$ to~$p$ has a representative induced by a structured classification. If~$p$ is univalent and this space is nonempty, the classification can retain a prescribed structured classification on a subobject of~$X$.
\end{proposition}
\begin{proof}
The universal equivalence witness gives an actual homotopy inverse to the map from the decoding to the pullback of $p$. The decoding has filling, so Lemma~\ref{lem:correct} makes it a model fibration. In particular a partial decoding, being a pullback of this fibration, is already a model fibration. For a partial code over a mono and a chosen $y:X\to Y$, apply Lemma~\ref{lem:glue} to the boundary witness with base family $y^*p$. The new family has the prescribed local composition, and its equivalence witness extends the old one. Relative classification by $V^c$ gives the required literal extension of the code. This proves the first claim.

For the assertion about squares, use the model fibration over $X$ with fiber~$\sum_{y:Y}\Eqv(F_x,Z_y)$. Its derived sections are exactly the derived cartesian squares, including the top comparison. The first coordinate of a section is a classifying map and the second is an equivalence to the pulled-back family. Since~$X$ is cofibrant, one may take a literal section in any component. If two sections over a subobject~$D\hookrightarrow X$ lie in the same component, a single interval homotopy represents their agreement. Indeed all objects are cofibrant, the section target is fibrant in the slice and~$D\times\I$ is a cylinder there. Filling extends this homotopy from~$D\times\I$ and the initial end of~$X\times\I$. The new section is in the same component and agrees literally on~$D$. For univalent~$p$ the space of classifying squares on the subobject is contractible when inhabited. This gives the required homotopy to the section determined by the prescribed square. Now classify $F$ with its composition relative to the boundary and transport the section across that isomorphism. The composite with the decoding witness is the selected comparison.
\end{proof}

\subsection{Reading back the old theory}\label{sec:read}
Work in $\Q_{\A}$. Choose representatives $p_i:Z_i\to Y_i$ of $ju_i^H$ by model fibrations between fibrant objects. They are univalent by logicality. Choose $\kappa_i$ successively large enough for the site, interval, subobject classifier, the chosen $p_i$ and all earlier classifiers and decodings. Use $W(p_i)$ as universe, with its decoding $d_i$. In particular $[d_i]\simeq ju_i^H$ as arrows. Univalence and closure under the old operations are properties of the images of these arrows in~$\PP(\A)$. We use Proposition~\ref{prop:class} on the following parameter objects to turn these properties into strict operations. The procedure at each level is to choose its decoding first, the constructors and gluing next, and the cap on the universe last.
\begin{enumerate}
\item Unit, pairs and functions are represented by the terminal family, composite and dependent product. Their compositions are the operations of~\cite[\S4.5]{CCHM}, with the unique cap for unit. For pairs fill the first input and compose the second over the filling. For functions fill an argument backwards and compose the values on it. For example the parameters for dependent sums and products are
\begin{equation*}
             \sum_{a:W(p_i)}\big(D(a)\to W(p_i)\big)\,,
\end{equation*}
where~$D(a)$ denotes decoding of the structured code. Hence the map from the generic domain to its parameter object is a pullback of~$d_i$, in particular a model fibration. Thus the parameters and evaluation localize to the images under~$j$ of their old counterparts by Lemma~\ref{lem:model} and logicality. Closure of~$u_i^H$ supplies the derived classification. Proposition~\ref{prop:class} gives codes and term bijections.
\item Over lines of codes and two endpoints take lines of decoded values with the specified ends. This family is small and model fibrant by the cartesian pushout product axiom. The constant-code inclusion into the code-line object is an equivalence by contraction. Pulling it back to include the endpoints remains an equivalence, since the endpoint data form a fibration. On this subbase the path family represents the relative diagonal. The old tower classifies relative diagonals of its small families. Since transport along an equivalence of bases induces an equivalence of slices, this gives classification over the whole parameter object. Use pointwise composition with both endpoints in the tube. In~$M$ a mark is any predicate in~$\Omega$ on whose extent the path is constant at its first endpoint. Syntactic marks enter via~$\F\hookrightarrow\Omega$. To extend a mark along a mono, compose its domain mono with that inclusion. Constancy still holds on this domain. Thus forgetting the mark is a trivial fibration and the same classification applies. Compose marked constructors by the path cap with the terminal tube mark composed with its support mono. Use the prefix of Section~\ref{sec:marked} for elimination.
\item For gluing use~\eqref{eq:glue} with an arbitrary predicate in~$\Omega$. The output is equivalent to its base, hence classified, and Proposition~\ref{prop:class} retains the actual local code and the whole decoding isomorphism on the face. This ensures the full-face equality of codes. Introduction and elimination are the pair operations of~\eqref{eq:glue}.
\item Once gluing at level $i$ has been chosen, the cap for the universe itself is the code
\begin{equation}\label{eq:ucap}
 \Glue[\chi\mapsto (E(1),\mathsf{equiv}^{\,k} E(\neg k))]\,A_0
\end{equation}
for a tube of codes $E$ with face $\chi$ and bottom $A_0$. The equivalence on the reversed line is formed from the decoded compositions. The auxiliary gluing just constructed allows any~$\chi:\Omega$ here, so this defines a cap for every semantic box. Its boundary follows from the full-face equation. Restricting to~$\chi:\F$ gives the syntactic computation. At the next level classify the universe with this composition, and also classify the preceding decoding to implement lifting of types with its natural bijection of terms. The old hierarchy classifies both~$U_i\to 1$ and~$u_i$ at level~$i+1$. The latter classification transports the original cap, giving exactly the required equation for a lift.
\end{enumerate}
Take a type to be a code map and a term to be a section of its decoding. Use the split presentation in which reindexing is precomposition on codes and on their section maps. The classifying isomorphisms identify the terms of a constructed type with sections of the explicit family. In particular we read a term of the universe code as a code at the preceding level by the chosen bijection, and use its prescribed inverse in the other direction. The two composites are identities even though the chosen sets presenting the two sides may differ. Evaluation of the generic classifying square and its isomorphism defines the term operations after each substitution. Thus substitution laws and the specified computation laws hold literally, including when a code is restricted to a face. This gives a strict interpretation $M$ of $C$.

\paragraph{The first inverse.} On pure contexts $[M]$ lands in the image of $j$ by induction. Each extension is a derived pullback of $[d_i]$ along a map between objects in the image of the fully faithful left exact $j$. Homotopy equivalences go to equivalences, using the marked-path interpretation. Hence for a functor $P:\KC\to\KH$ we have
\begin{equation}\label{eq:pj}
 [M]|_{\B}\simeq jP\qc,\qquad PJ\simeq\id_{\KH}\,.
\end{equation}
For the second equation, $PJ$ is logical and preserves the universes. Indeed the first equation evaluated on the image of an old universal display identifies~$jPJu_i^H$ with~$[d_i]\simeq ju_i^H$. The comparisons for display pullbacks and products are equivalences after applying~$j$ by the preceding calculations. The fully faithful~$j$ reflects equivalences. For a composable pair, replace the second map by a display and transport the first map along the equivalence of its target with the new middle object. Replace this first map by a display over the new middle object. Both factorizations can be made at a common level. Hence the comparisons on displays suffice for general dependent products. Apply Lemma~\ref{lem:rigid}. Applying~$P$ to a cubical section now yields a derived old section, and Lemma~\ref{lem:syntax} gives an old term. This proves ordinary conservativity independently of the rest of the argument.

\section{Correspondences on the cubical sieve}\label{sec:cor}
Now work in $\Q_{\B}$. The two side interpretations are $T_C$ and $T_M=rM$. The subscripts $C,M$ distinguish the sides. On pure contexts their localizations are
\begin{equation}\label{eq:test}
 [T_C]\simeq\yo'_{\B}\qc,\qquad
 [T_M]\simeq\yo'_{\B}JP\qc \,.
\end{equation}
These follow from Lemma~\ref{lem:tests}, Theorem~\ref{prop:collage} and~\eqref{eq:pj}. The second identification is natural on all substitutions since $r$ is ordinary restriction. The pure context for a universe and its decoding on the $M$ side is already sent to $\yo'_{\B}Ju_i^H$ by $[r d_i]\simeq rj u_i^H$. In particular we can identify the two universal families before we know that~$JP\simeq\id$. The problem is to extend this identification to a comparison natural in all cubical terms.

\subsection{Strict operations and derived products}
As in~\cite[\S3.4]{Peng}, for the comparison we use the endpoint-generated faces $\F$ for simultaneous operations. All monos remain available for independent vertical lifting. A face on a test object is a map into~$\F$, interpreted on the~$M$ side through~$\F\hookrightarrow\Omega$. Over $(b,n)$, extents are finite unions of coordinate faces. Intersections of the constituent coordinate faces are coordinate faces or empty. Each nonempty intersection is represented by substituting the fixed endpoints into the free list. Hence partial data over the extent are matching data on this finite diagram. On the syntactic side this is the system and locality rule. On the other side this follows by restriction to the sieve and the ordinary formula for partial sections. Both sides preserve lines over a given line literally by adjoining one coordinate. They preserve the indicated face quantification by the generic-coordinate calculation. Fullness of a face can be tested on its extent, since the generic cube lies on no proper union of its coordinate faces. A face defined on another face has composite extent in $\F$. Indeed on each basic piece of the outer face extend its inner formula by ignoring the fixed coordinates, meet with that piece and take the union. The resulting face is determined by its extent and hence natural.

This description also treats dependent data on a face. For the first entry of a telescope take a matching family on the basic pieces. After fixing it, take the second entry in the fibers over its restrictions. The equalities on intersections make these fibers the restrictions of a single family. Induction treats the remaining entries, since taking matching families commutes with pullback. For a general test presheaf~$X$ the construction is natural on the representables over~$X$, hence gives a section on the full extent in~$X$. In particular testing a system of local terms gives precisely the corresponding partial section. For paths the inverse operations are evaluation in a fresh dimension and abstraction. For gluing the description by pairs in~\eqref{eq:glue} follows on the syntactic side from the introduction, ungluing and~$\eta$ equations of~\cite[Fig.~4]{CCHM}.

For a dependent function type retain the actual domain and family on each side. Concretely take the pure parameter context
\begin{equation*}
              \Theta_i=(a:\U_i,\ b:a\to\U_i)
\end{equation*}
where the domain of~$b$ is lifted as needed. A side parameter over~$X$ is a map~$X\to T_e\Theta_i$. A syntactic family is represented by its abstraction, so evaluation at a variable recovers the family by~$\beta$. Write $A_e\to X$, $B_e\to A_e$ and $F_e\to X$ for the tested domain, family and function object, where $e=C,M$. Their maps are pointwise Kan. We use the canonical comparison
\begin{equation}\label{eq:pi}
 [F_e]\longrightarrow\Pi_{[A_e]/[X]}[B_e]
\end{equation}
induced by the actual evaluation. This is an equivalence. At the generic parameter on the $C$ side the objects and evaluation have pure contexts, so use Lemmas~\ref{lem:syntax} and \ref{lem:tests}. On the $M$ side use the sieve restriction and Lemma~\ref{lem:model}. Pull back to an arbitrary parameter by derived base change, valid by pointwise Kan maps. For the abstraction rule we also retain the side body, represented by its actual abstraction on each side. Formula~\eqref{eq:pi} concerns the localized evaluation map. It does not identify all presheaf functions on syntactic arguments with syntactic functions.

\subsection{The graph classifier}
We use the graph construction of~\cite[\S4]{Peng} in~$\Q_{\B}$. All equivalences in this section are detected by ordered boxes at each object of~$\B$.
Suppose $A_C,A_M$ are pointwise Kan families over $X$, with the side compositions specified for faces in $\F$. Put $D_A=A_C\times_X A_M$. A correspondence is a small model fibration
\begin{equation*}
 R_A\to D_A
\end{equation*}
whose two projections to the sides are weak equivalences, with a choice of simultaneous composition over $X$ on $\F$ projecting literally to the two side caps. Both projections are pointwise trivial Kan fibrations by composition with the projection of $D_A$. In particular both projections remain equivalences after every change of parameter. The vertical model fibration controls variation with the two side values fixed. Simultaneous composition controls variation of the two values themselves.

\begin{lemma}[Simultaneous caps]\label{lem:sim}
For a model fibration $R_A\to D_A$ the simultaneous cap structures are representable in the parameter and can be chosen relative to a subobject on which they have been given.
\end{lemma}
\begin{proof}
In the construction of~$V^c$ use faces in~$\F$ and impose the two output equations by equalizers. More precisely, if~$B\to X^\I$ is the object of choices over each line, the representing object is~$X\times_{\nabla(X^\I)}\nabla B$. A map into it over~$X$ chooses a cap for every line in the new parameter, including lines that vary in that parameter. In the generic parameter $Z$ of boxes let $Z'$ be the subobject of boxes with base line entirely in the prescribed part. Fill both side boxes by~\eqref{eq:fill} to obtain a line of pairs. Over $Z'$ use~\eqref{eq:fill} with the prescribed simultaneous cap, and on the tube extent $D$ use the tube. These lines agree and project to the chosen side fillings. Lift vertically from
\[
\begin{tikzcd}[row sep=large,column sep=huge]
 ((Z'\cup D)\times\I)\cup(Z\times\{0\})\arrow[d,hook]\arrow[r] & R_A\arrow[d]\\
 Z\times\I\arrow[r,"{\text{side fillings}}"']\arrow[ur,dashed] & D_A
\end{tikzcd}
\]
and take the endpoint. The left arrow is the pushout product of~$Z'\cup D\hookrightarrow Z$ with the zero endpoint. The same argument works on a specified subobject of boxes closed under the reparametrization and bottom-face addition of~\eqref{eq:fill}. The formula then recovers its prescribed cap at~$i=1$.

\end{proof}

Factor each $A_e\to X$ as a trivial mono $\iota_e:A_e\hookrightarrow\widehat A_e$ followed by a model fibration. Put
\begin{equation*}
 E=\Eqv_X(\widehat A_C,\widehat A_M),\qquad
 G_f(a,b)=\Path_{\widehat A_M}(f\iota_C a,\iota_M b)\,.
\end{equation*}
These are model fibrations over $X$ and $E\times_X D_A$, respectively. The latter is the homotopy graph of $f$. Both projections of the total graph to the sides over~$E$ are weak equivalences. Indeed this holds on the replacements by the mapping path construction. The maps~$\iota_e$ compare pointwise Kan families over~$X$. By Lemma~\ref{lem:model} their product over~$X$ is a weak equivalence and remains so after every change of parameter~$Y\to X$, in particular~$E\to X$. Pulling the graph back along the product comparison gives a weak equivalence of total graphs by right properness. Comparing the projections gives the assertion on the original sides.

Choose an inaccessible~$\kappa$ above the sizes of these generic families, their graph, the site and the objects at earlier levels. Here a small relation has fibers of cardinality~$<\kappa$ at each test, also when the parameter is changed. The object $\Corr_X(A_C,A_M)$ consists of $f:E$, for each pair of side values a small code with composition and a witness of equivalence to $G_f(a,b)$, and a simultaneous cap for the resulting relation. Equivalently use $W$ of~\eqref{eq:w} on the graph fibration, take a dependent product over pairs and then adjoin the structures of Lemma~\ref{lem:sim}. The graph base need not be fibrant.

\begin{proposition}[Correspondence codes, cf.~{\cite[Thm.~4.2]{Peng}}]\label{prop:cor}
The map $\Corr_X(A_C,A_M)\to E$ is a trivial fibration. The decoding is a correspondence. Every correspondence of the specified size over a change of parameter~$Y\to X$ admits a classifying square, retaining a specified square and code on any subobject of $Y$. The represented equivalence after localization is the span of the two projections.
\end{proposition}
\begin{proof}
Given a partial code and a total $f$, use Proposition~\ref{prop:class} on the graph over the pairs to extend the vertical code with its equivalence. Use Lemma~\ref{lem:sim} for simultaneous composition. This proves the lifting claim and the graph witness gives the projection equivalences.

Conversely, for a given correspondence $R$ take the family over $Y$ of graph witnesses
\begin{equation*}
 H_R=\sum_{f:E}\ \prod_{(a,b):D_A}\Eqv\big(R(a,b),G_f(a,b)\big)
\end{equation*}
with the indicated base changes understood. This is a model fibration. The index map of the product is pointwise Kan, so Lemma~\ref{lem:model} computes its derived meaning. In the localized slice, a map over pairs from $R$ to the graph of $f$ is a homotopy $f\pi_C\simeq\pi_M$, after the two replacements. The map to the graph is automatically an equivalence since both projections to the first side are equivalences. More precisely, work over any~$Z\to Y$ and suppress the pullbacks to~$Z$. Write~$\operatorname{Equiv}_{/Z}$ for the space of equivalences in the localized slice. The derived section space of~$H_R$ over~$Z$ is
\[
 \operatorname{hofib}_{\iota_M\pi_M}\!\left(
 \operatorname{Equiv}_{/Z}(\widehat A_C,\widehat A_M)
 \xrightarrow{\,(-)\circ\iota_C\pi_C\,}
 \operatorname{Equiv}_{/Z}(R,\widehat A_M)\right).
\]
Indeed the path in the graph, evaluated at each related pair, is exactly the homotopy in this fiber. The projections~$\pi_e$ and the maps~$\iota_e$ remain equivalences under this change of parameter. Precomposition is therefore an equivalence, and the fiber is contractible. The slice Yoneda lemma makes~$H_R\to Y$ an equivalence, and it is already a model fibration. Extend the prescribed graph witness. Choose vertical composition relative to the old part by the filling of the vertical fibration, using the universal box and the same relative argument as in Lemma~\ref{lem:sim}. Classify its small underlying family and its operation relative to the old part. Transfer the witness and the given simultaneous caps by this isomorphism. This produces the required classification and identifies the represented equivalence.
\end{proof}

Use the proposition over $V_C\times V_M$, the pair of tested universe bases at a fixed level, on their two universal families. Denote the resulting classifier by $V_*$. The map $V_*\to V_C\times V_M$ is a model fibration. Both projections to $V_e$ are equivalences. In fact the two tested universal arrows have equivalent univalent images $\yo'_{\B}u_i^C$ and $\yo'_{\B}Ju_i^H$, using the definition of $J$ and the construction of $d_i$. In the localized category the equivalence object between the two decodings is consequently a diagonal up to this identification, so both its projections are equivalences. The assertion follows by Proposition~\ref{prop:cor}. Simultaneous caps for $V_*$ are given below by the universe computation itself.

The distinction between the two kinds of composition is essential here. The vertical composition is part of the small code compared with the graph. When interpreting a syntactic box one uses the simultaneous cap, which projects to the specified side terms. Replacing that cap by an arbitrary lift of the pair of endpoints would lose the judgmental computation rules.

\section{The second inverse}\label{sec:inverse}
We now construct the comparison that keeps track of the component of a cubical term. Following~\cite[\S5]{Peng}, we interpret each context~$\Gamma$ by a span
\begin{equation*}
 T_C\Gamma\ \longleftarrow\ X_\Gamma\ \longrightarrow\ T_M\Gamma \,.
\end{equation*}
The two legs agree on the values of all declared dimensions and hence on the extent of each face. Start with~$X_{()}=1$. A dimension extension replaces~$X$ by~$X\times\I$, and a face restriction replaces it by its extent. Let~$\bar A:X\to V_C\times V_M$ be the paired codes for a type and let~$\bar a$ be the paired values for a term. The displayed judgments are given by strict sections
\begin{equation}\label{eq:display}
  \mathrm{Ty}_*(A)=\Sec_X(\bar A^* V_*)\,,\qquad
  \Tm_{*,A_*}(a)=\Sec_X(\bar a^*R_A)\,,
\end{equation}
where~$A_*$ is a choice in the first space and~$R_A$ its decoding over the pair of value families. Context extension takes the total space of~$R_A$. The last variable is the tautological section. A map to an extension consists of the preceding map of spans together with a section over the pair of side terms. Substitutions to dimension extensions append the given word, and those to a restriction factor uniquely through the common extent.

A substitution acts on~\eqref{eq:display} by precomposition. A choice made separately at each substitution need not respect this action. We make each choice once at the object of all its parameters and then pull it back. Consider, for example, the parameters of a dependent product. With~$\Theta_i$ as in Section~\ref{sec:cor}, set
\begin{align*}
 H_A&=(T_C\Theta_i\times T_M\Theta_i)
         \times_{V_C\times V_M}V_*,\\
 H_B&=\sum_{h:H_A}\ \prod_{w:R_A(h)}
       V_*\big(B_C(h,\pi_C w),B_M(h,\pi_M w)\big).
\end{align*}
Here~$h$ consists of the two actual side parameters and a code relating their domains. The fiber~$R_A(h)$ is the total space of related arguments, and~$B_e(h,-)$ evaluates the side family of codes. We write~$V_*(a,b)$ for the fiber over the pair of codes~$(a,b)$. A map~$X\to H_B$ chooses precisely those data and a displayed family on related arguments. Reindexing along~$X'\to X$ restricts this same family. Only the two side interpretations apply to the abstraction coding the family. The product in~$H_B$ is an ordinary presheaf product, so its formation requires no displayed product rule at level~$i+1$.

The same construction with pullbacks and equalizers imposes endpoint and boundary data. For a body of a function we keep its two side abstractions and a section over the related arguments. Once the small vertical relation, its projection equivalences and its simultaneous cap have been constructed at the generic parameter, Proposition~\ref{prop:cor} gives the code with a fixed decoding isomorphism. All term operations use this isomorphism and its inverse.

\subsection{Functions, pairs and paths}
For unit use a singleton. For pairs use
\begin{equation*}
 R_\Sigma((a_C,b_C),(a_M,b_M))
 =\sum_{w:R_A(a_C,a_M)}R_B(w,b_C,b_M)\,.
\end{equation*}
The map to the pair of side values is a composite of base changes of vertical model fibrations. Each projection is a composite of pullbacks of pointwise trivial Kan fibrations. Fill the first triple, then compose the second over it. This gives the pair cap with the two prescribed projections. The displayed pairing and projections are literal pairing and projections of sections, so the pair equations hold strictly.

For functions, let~$a=(a_C,a_M,w)$ range over the total space of related arguments. Set
\begin{equation*}
 R_\Pi(f_C,f_M)
 =\prod_{a:R_A}R_B(w,f_C(a_C),f_M(a_M))\,.
\end{equation*}
This product is a vertical model fibration by Lemma~\ref{lem:model}, since~$R_A\to X$ is pointwise Kan. To check its projections write $D_F=F_C\times_X F_M$ and $D_B$ for the pair of value families pulled back to $R_A$. For the evaluation $e:D_F\times_X R_A\to D_B$ and projection $p:D_F\times_X R_A\to D_F$, the strict vertical relation is $\Pi_p e^*(R_B\to D_B)$. First compute this pullback using the model fibration $R_B\to D_B$, then the product along the pointwise Kan $p$. Both steps are derived. Now derived base change and preservation of pullbacks by the derived product identify the total object with
\begin{equation*}
 [D_F]\times_{\Pi_{[R_A]/[X]}[D_B]}\Pi_{[R_A]/[X]}[R_B]\,.
\end{equation*}
The map out of the first factor into the base is an equivalence by~\eqref{eq:pi} and the two projections from $R_A$. For each side the projection from~$R_B$ is an equivalence to the corresponding pulled-back value family. After taking products along~$[R_A]\to[X]$, the latter family gives~$[F_e]$ by~\eqref{eq:pi}. Thus each projection from the total function relation is an equivalence. Abstraction uses the two actual abstractions and the displayed body on related inputs. Application evaluates these. The $\beta,\eta$ laws follow from the two side equations and the ordinary product on the relation. For the cap fill the related argument backwards and compose related outputs along it. Projection gives the prescribed side caps.

\paragraph{Dependent paths.} For a family over~$X\times\I$ use the family of lines in $R_A$ over the prescribed two paths with their specified related endpoints. To check fibrancy, first leave the endpoints free. Write~$\operatorname{Line}_X Z$ for the family over~$X$ of sections of~$Z$ along the interval, and~$Z_j$ for its endpoint families. Set~$R=R_A$, $D=D_A$. The map
\[
 \operatorname{Line}_X R\longrightarrow
 \operatorname{Line}_X D\times_{D_0\times_XD_1}(R_0\times_X R_1)
\]
is a model fibration. By adjunction a lift against a trivial mono asks for a lift in~$R\to D$ against its pushout product with~$\partial\I\hookrightarrow\I$. Fixing endpoints gives the required small vertical fibration. On each side the endpoint evaluation is pointwise Kan by the tested dependent path display. The displayed factorization therefore makes evaluation at both endpoints pointwise Kan on the middle object as well. Evaluation at zero is an equivalence. An inverse fills with empty tube, and for a given line $v$ the filling with extra tube $(s=0)\mapsto v$ interpolates between $v$ and this chosen filling. The same formula works on triples. The comparisons on free lines and on endpoint pairs are therefore equivalences. Taking the derived pullback at the prescribed endpoints proves the claim for paths. For composition in~$i$ of paths in~$r$, evaluate the path of triples at~$r$ and use
\begin{equation*}
 \langle r\rangle\comp^i A(i,r)
  [\phi\mapsto p_i(r),\ (r=0)\mapsto a_0(i),\ (r=1)\mapsto a_1(i)]\,p_0(r)\,.
\end{equation*}
Here~$a_0,a_1$ are the two endpoint triples. The added faces force the endpoints of the resulting path. The two endpoint equations and path $\beta,\eta$ hold by evaluation and abstraction.

All smallness estimates here are relative to the chosen level. Side displays are pullbacks of fixed bounded maps. Vertical products are along small maps, and the interval, face presheaf, and subobject classifier have already been included in the bound.

\subsection{Marked identities}\label{sec:id}
A mark is part of the data of a constructor. An arbitrary identity variable supplies none. A displayed identity must admit the constructor computation and still allow elimination at an arbitrary variable. Use the following version of the partial-map construction of~\cite[\S5.3]{Peng}. Write $P_e,I'_e$ for path and identity families at the given endpoints, and put $D_I=I'_C\times_X I'_M$. Let $D$ consist of triples of related paths $\omega$ with a common face $\psi:\F$ on which the triple is constantly the first endpoint. Map $D$ to $D_I$ by the two constructors.

Forgetting the mark on $D$ gives an equivalence to the total path relation, since the mark can be deformed to the empty mark by $\psi\wedge(i=0)$. Thus each constructor map from~$D$ to~$I'_e$ is homotopic to the composite of forgetting the mark, projecting to the side path and applying~$m_e$. Each of these three maps is an equivalence by the path calculation and Section~\ref{sec:marked}. These arguments are over the endpoint parameter and persist under substitution. Put $S'=(\epsilon_C,\epsilon_M)^*R_{\Path}$ over $D_I$. Its projections are equivalences by the two side equivalences and right properness. The homotopies from $\omega_e$ to $\epsilon_e(\omega_e,\psi)$ lift, starting at the given related path, by vertical filling. The endpoint gives $d:D\to S'$ over $D_I$.

In the ordinary presheaf slice over $S'$ form the partial-map classifier of $d$,
\begin{equation*}
 O=\sum_{\phi:\Omega_{S'}}D^\phi,\qquad D\lhook\joinrel\longrightarrow O\,,
\end{equation*}
where $D^\phi$ means sections on the indicated subterminal in the slice. An element over~$Y\to S^\prime$ is a mono~$Y_0\hookrightarrow Y$ together with a map~$Y_0\to D$ over~$S^\prime$. Across a mono~$Y\hookrightarrow Z$ compose the two domain monos and keep the map to~$D$. Thus $O\to S'$ is a trivial fibration and the total-domain inclusion is a mono. The family $D$ is small by the face and constancy conditions, and the same holds for $O$ relative to $S'$. Take $R_{\Id}=O$. It is a model fibration over $D_I$ and its projections are pointwise trivial Kan fibrations. The mono $D\to O$ is a weak equivalence by comparison with either projection. All of this persists after any change of the ambient parameter, since the partial-map classifier commutes with change of base and the preceding equivalences were stable in that parameter.

On boxes with bottom and tube in~$D$, let the tube be~$(\omega,\psi)$ on~$\phi$ and the bottom be~$(\omega_0,\psi_0)$. Prescribe the cap
\begin{equation}\label{eq:idcap}
 \big(\comp^i\Path_A(a_0,a_1)[\phi\mapsto\omega]\,\omega_0,\quad
                  \phi\wedge\psi(1)\big)\,,
\end{equation}
where the second component denotes composition of the terminal mark with the tube inclusion. These data give an element of $D$ since the path is constant as required on that composite face. The condition for using~\eqref{eq:idcap} defines a subobject by universal quantification over the tube. It is preserved by the reparametrization in~\eqref{eq:fill}, since the added bottom is a constructor. The read-off is unambiguous because $D\hookrightarrow O$ is mono. Lemma~\ref{lem:sim} extends the specified caps.

For elimination, use the universal context of motives and reflexivity methods, allowing the second endpoint to vary. Both side eliminator values are already fixed. Over the constructor mono the required third value is obtained by simultaneous composition in the motive along the marked prefix, with reflexivity method fixed on $\psi$. Equation~\eqref{eq:elim} on triples projects exactly to the two constructor computations. Write~$L\to O$ for the pullback of the motive relation at these two fixed values. The extension problem in the presheaf category is
\[
\begin{tikzcd}[column sep=8em,row sep=large]
 D \arrow[d,hook,"\sim"'] \arrow[r,"{\text{prefix composition}}"] & L \arrow[d]\\
 O \arrow[r,equal]\arrow[ur,dashed] & O .
\end{tikzcd}
\]
The right edge is a vertical model fibration. The chosen diagonal therefore agrees literally with the prescribed value on every constructor. The motive is a family over all endpoints and identities. The choice of this entire family and its reflexivity method is made before adjoining the identity being eliminated. The constructor inclusion in that context is therefore a base change in the ambient parameters, where we have proved stability. The full mark gives literal reflexivity computation. This proves the eliminator and the two constructor-specific computations without a case split on the syntactic identity variable.

\subsection{Gluing and the universe cap}
Following~\cite[\S5.4]{Peng}, let $f:T\simeq A$ be on a face $\phi$, with side glued families $G_e$. Work over $D_G=G_C\times_X G_M$. Pull the vertical $R_A$ back along the two ungluing maps to obtain $F'$. Those side maps are interval homotopy equivalences by the cubical ungluing theorem~\cite[Thm.~9]{CCHM} and its actual tested inverse data. Thus $F'\to R_A$ is a weak equivalence by right properness. Comparing projections gives equivalences $F'\to G_e$. On the face the displayed function gives
\begin{equation*}
 f_*:R_T\longrightarrow F'|_\phi \,.
\end{equation*}
It is a weak equivalence by comparison over one side, with $G_e|_\phi=T_e$. The argument also works over every parameter, including this face, using the tested inverse data and the stable projections. Both families are model fibrations over the face in $D_G$, so the equivalence admits a witness. Use Lemma~\ref{lem:glue} over $D_G$ to give the vertical model fibration
\begin{equation*}
 R_G=F'\times_{\Pi_\phi(F'|_\phi)}\Pi_\phi R_T\,.
\end{equation*}
Its sections are exactly pairs of witnesses $a_*,t_*$ with $a_*|_\phi=f_* t_*$. This gives the strict introduction, ungluing and $\eta$ equations. The vertical equivalence has been used only for fibrancy of the displayed family. For \emph{simultaneous} composition use the actual cap calculation of Section~\ref{sec:tower} on triples, using the given related equivalence term with its two side witnesses. The local filler and the path~$\omega$ use simultaneous compositions for~$T$ and~$A$. The extension inside the fiber uses the related center and contraction, together with the pair and path operations. Finally~\eqref{eq:gcap} composes in the base and forms a glued pair. Thus both projections are the specified side caps, and on a full face the local cap is recovered. Apply Proposition~\ref{prop:cor} relative to the full local classification on the face.

The simultaneous cap of $V_*$ is now~\eqref{eq:ucap} on triples. The equivalence on the reversed line uses only the decoded compositions. This order avoids defining the universe cap in terms of its own code at the next level. Encode $V_*$ there, and classify the previous decoding transported along the two side lifts to obtain the lifted correspondence with the same terms and caps. The decoding isomorphism identifies a displayed term of this universe with the type section in~\eqref{eq:display}. The level convention of Section~\ref{sec:intro} is important. There is no independent judgmental equation forcing the new formation choices to equal those obtained by lifting their input data from a lower index.

The parameter construction respects locality of equality. On overlapping basic faces the two restrictions of any operation have identical parameter maps by induction, including under binders since pulling back a context extension gives the corresponding extension. The same chosen operation at the generic parameter therefore gives identical restrictions of the output, including the code. Systems glue uniquely on the extents, and equality is checked by refinement to the pairwise intersections. The empty extent has its unique section. This verifies the structural laws of the displayed interpretation.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Applying this interpretation to syntax gives the natural span $T_C\leftarrow X_{(-)}\to T_M$. On pure contexts both legs are weak equivalences. At the terminal object this is immediate. At a term extension each leg factors through the pullback of its side display to the preceding middle object. For~$e=C,M$ the factorization is the top row of
\[
\begin{tikzcd}[row sep=large,column sep=large]
 X_{\Gamma.A} \arrow[r,"\sim"] &
 X_\Gamma\times_{T_e\Gamma} T_e(\Gamma.A)\arrow[r]\arrow[d] &
 T_e(\Gamma.A)\arrow[d]\\
 & X_\Gamma\arrow[r,"\sim"'] & T_e\Gamma .
\end{tikzcd}
\]
The first map is the projection of a correspondence. The square is a strict pullback and its right edge is pointwise Kan. Thus the second map is a weak equivalence by the induction hypothesis and right properness. A face restriction would not in general give this argument. The induction only uses pure contexts, while naturality covers arbitrary cubical terms. Thus~\eqref{eq:test} gives
\begin{equation*}
 \yo'_{\B}\qc\simeq [X_{(-)}]|_{\B}\simeq\yo'_{\B}JP\qc\,.
\end{equation*}
Full faithfulness of $\yo'_{\B}$ and of restriction along $\qc$ gives $JP\simeq\id_{\KC}$. Together with~\eqref{eq:pj} this proves equivalence.

Pass to the induced equivalence on slices over $\qh\Gamma$ and $\qc J_0\Gamma$. It gives an equivalence between the spaces of sections of $A$ and $J_0A$. Lift the component of $t$ and choose a literal section $u$ there by Lemma~\ref{lem:syntax}. The equality of components is a fiberwise homotopy in the cubical syntax. By Section~\ref{sec:marked} this gives exactly~\eqref{eq:strong}. Apply this to the universe and unglue or transport along the resulting path of codes to obtain the assertion on types.
\end{proof}

\section{Parameters and strict contextual models}\label{sec:models}
The section comparison has two useful consequences. Parameters convert free declarations into old variables, and term lifting over pure contexts can be detected even in models with interleaved face and dimension declarations. The latter fact is what permits passage to categories of strict models.
\subsection{Free declarations and a lifting criterion}
\begin{proposition}\label{prop:free}
The term assertion persists under the addition, on both sides, of corresponding well-founded lists of new symbols in old telescopes with no new judgmental equations. They may include witnesses for internal identity assertions about earlier symbols.
\end{proposition}
\begin{proof}
A finite derivation uses finitely many declarations with their dependencies. Indeed each has finitely many direct dependencies, and the dependency tree is well founded and finitely branching. Replace a local symbol $c:(\Delta\vdash A)$ by a variable $z_c:\Pi_\Delta A$ in a parameter prefix, using a universe for a type declaration and lifting the telescope to a common level. The term bijection for each lift identifies the result of application with a term at the original level. Read each occurrence under substitution as iterated application. The cubical prefix is the translation of the old one. Apply~\eqref{eq:strong} in the enlarged context, then substitute the iterated abstractions of the original symbols. Judgmental $\beta$ recovers the occurrences, including the prescribed endpoint of the path.
\end{proof}
This covers, for instance, an axiomatized pushout with constructors, methods and computation \emph{terms}. The path computation uses explicit transport along the two point witnesses. A primitive rule that computes judgmentally on a constructor requires additional work.

There is also a criterion that isolates just how much type lifting suffices. It uses the family of paths ending at the specified term, so it tests one family for each term.

\begin{proposition}\label{prop:criterion}
Suppose a translation~$J_0$ commutes with substitution and telescope abstraction, preserves dependent products, sums and the term bijections for lifts, and sends identities to the marked identities of Section~\ref{sec:marked}. Suppose also that it reflects closed inhabitation. Then strong lifting~\eqref{eq:strong} is equivalent to the following condition. For every closed old type~$X$ and closed term~$t:J_0X$, the family~$\Id_{J_0X}(x,t)$ over~$x:J_0X$ is fiberwise equivalent to~$J_0B$ for some old family at the level of~$X$, written~$x:X\vdash B(x)$.
\end{proposition}
\begin{proof}
The total space of the specified identity family has a point at~$t$. Transfer it across the given equivalence. Reflect inhabitation of~$J_0(\sum_{x:X}B(x))$ to obtain an old pair~$(u,v)$. The image of~$J_0v$ under the fiber equivalence at~$J_0u$ gives an identity from~$J_0u$ to~$t$, hence a path. Conversely, such a path gives the required comparison with~$B(x)=\Id_X(x,u)$ by transport. Finally lift the telescope and its result type to a common level. Apply closed lifting to the dependent abstraction of the given term, then evaluate the resulting path at the variables. Evaluating in a fresh dimension and using the inverse term bijection gives a line at the original level, which we reabstract.
\end{proof}

\begin{corollary}\label{cor:notation}
Theorem~\ref{thm:main} continues to hold if~$C$ is extended by any collection of external dimension binders judgmentally equal to their substitution-natural expansions in the original dimension syntax, provided these expansions validate the stated face equations.
\end{corollary}
\begin{proof}
Expand recursively under binders, with fresh names. Dimension equality on a basic face is equality after its endpoint substitutions, and equality on a union is tested on its pieces~\cite[\S4.1]{CCHM}. Naturality therefore makes expansion well defined in restricted contexts. Induction on the rules gives an inverse to inclusion on contexts and substitutions modulo judgmental equality. The face equations hold after expansion by hypothesis, and the translation is unchanged.
\end{proof}

\subsection{Localization of strict contextual models}
We use the fixed external syntax of~\cite[\S7]{Peng}. Let $\HH,\C$ be the ordinary categories of small strict contextual models of the two signatures with substitution by lists and strict maps preserving the specified operations. In $\C$, dimensions and faces are fixed external syntax and may be interleaved with term declarations. Write $R:\C\to\HH$ for the pure marked reduct. 
For a strict map~$g:N\to N'$ impose two lifting conditions at every context~$\Gamma$ of~$N$ and every level~$i$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For every~$\Gamma\vdash_N A:\U_i$ and~$g\Gamma\vdash_{N'}t:gA$ there is~$\Gamma\vdash_N u:A$ with an identity from~$gu$ to~$t$ in~$N'$.
\item For every~$g\Gamma\vdash_{N'}B:\U_i$ there is~$\Gamma\vdash_N A:\U_i$ together with an equivalence between~$gA$ and~$B$ in~$N'$.
\end{enumerate}
Write~$W_H,W_C$ for the resulting weak equivalences. In~$\C$ these conditions include impure contexts. Applying~(i) to a term of~$\U_i$ and using~$\mathsf{idtoeqv}$ gives~(ii) at the specified level. A free cellular old model is obtained from the initial one by successively adjoining type declarations at prescribed levels and term declarations of prescribed types in contexts already constructed, without new equations.
\begin{theorem}[Strict models, cf.~{\cite[Thm.~7.1]{Peng}}]\label{thm:morita}
Restriction~$R$ preserves and detects weak equivalences and has a left adjoint~$L$. Its unit is a weak equivalence on retracts of free cellular old models. It induces an equivalence
\begin{equation*}
 \C[W_C^{-1}]\simeq\HH[W_H^{-1}]\,.
\end{equation*}
\end{theorem}
\begin{proof}
\emph{Free extension.} Present~$LN$ by names for the types and terms of $N$ in their contexts, with its substitution and operation equations. This has the adjunction property by interpretation. On free cellular old models it just adjoins the translated declarations. Proposition~\ref{prop:free} gives the unit assertion, and lifting is closed under retracts.

\emph{Detection in pure contexts.} For a cubical model~$N$ take the ordered boxes
\begin{equation*}
 Z_N(\Gamma,A)_n=\Tm_N(\Gamma,i_1:\I,\ldots,i_n:\I\vdash A)\,.
\end{equation*}
They are Kan by filling. Restriction to a face is Kan since one can add the requested value on that face to the tube. Let~$g:N\to N^\prime$ be a strict map for which~$Rg$ is a weak equivalence. In a pure context term lifting gives surjectivity on components. It gives injectivity by lifting a path between two images as a term of a path type. This type represents the path space between vertices, since evaluation of free lines at both ends is Kan by adding endpoint faces and constant lines are an equivalence by the connection contraction. Iteration gives isomorphisms on all homotopy groups, hence~$Z_N(\Gamma,A)\to Z_{N^\prime}(g\Gamma,gA)$ is a weak equivalence. This reasoning applies to arbitrary cubical types over pure contexts, since the reduct keeps all such types.

\emph{General contexts.} Induct on the length of the context, with a subsidiary induction on the number of basic disjuncts in a final face. Absorb a final term variable by a dependent product, exchanging the fresh dimensions past it. A final dimension is absorbed by
\begin{equation*}
 \sum_{a_0:A(0)}\sum_{a_1:A(1)}\PathP_{i.A(i)}(a_0,a_1)\,,
\end{equation*}
using abstraction with endpoints and evaluation. This realizes the term comparison as a retract of the shorter comparison. A final basic face substitutes fixed endpoints through the earlier telescope, deleting the fixed dimensions. Insertion and omission of these coordinates are inverse under the restricted dimension equations. A contradictory face has its unique empty system. A union gives a pullback of restrictions over the intersection by locality and systems. It is a homotopy pullback by the Kan observation. Splitting off one basic disjunct reduces the number of disjuncts also in the intersection. Thus the comparison of boxes is a weak equivalence for every context. Surjectivity on components now gives a path to the prescribed term, which~$m$ converts into an identity. This proves detection. Preservation follows by restriction and the identity-path comparison.

\emph{Passage to localizations.} By~\cite[Cor.~5.31(2),(4)]{P} the weak type and term lifting conditions of~\cite[Def.~3.1]{KL} characterize equivalences of the localized context categories of old models. Our type lifting implies the ungraded condition there. Conversely their term lifting applied at~$\U_i$ yields the stronger same-level type lifting by the preceding argument, using the term bijection to read the resulting equivalence at level~$i$. Thus~$W_H$ has two-out-of-three. 

One can see the equivalence criterion directly in our grading. The levelwise slice and section argument of Lemma~\ref{lem:syntax} applies to any strict old model. Term lifting gives surjectivity on components of section spaces. Lifting an identity between images gives injectivity. Iteration on the identity displays compares the homotopy groups at every section, since these displays represent the relative diagonals. Packing the target context into a closed type identifies mapping spaces with section spaces of constant displays. Hence the induced functor is fully faithful, and lifting closed types gives essential surjectivity. Conversely an equivalence induces equivalences of slices, and lifting section components gives term lifting. This argument uses identity elimination at a fixed level before passing to the union. Preservation and detection now transfer two-out-of-three to the cubical class.

Construct a functorial free replacement $q:Q\to\id_{\HH}$ by adjoining at each finite stage names for all types and terms in the model over the images of available contexts and judgments. Index generators by the stage, source judgment and target datum. A map of models sends a generator to the generator for the image data, giving functoriality by induction. At the countable union every lifting problem has appeared at a finite stage and has a strict solution at the next one. Thus $q$ is a weak equivalence and $Q$ preserves weak equivalences. Naturality of the unit, its equivalence on free models and detection imply that~$LQ$ preserves weak equivalences. Both legs of~$\id\leftarrow Q\to RLQ$ are objectwise weak equivalences. On the other side use the composite
\begin{equation*}
                 LQR\xrightarrow{LqR}LR\xrightarrow{\varepsilon}\id_{\C}\,.
\end{equation*}
Applying $R$ and precomposing by the unit on $QR$ gives $qR$ by the triangle identity. Two-out-of-three and detection finish the proof.
\end{proof}

\section{Two changes of primitive rules}\label{sec:negative}
The comparison fixes the codomain of face quantification and the level of the base in~$\Glue$. Peng~\cite[\S8 and App.~B]{Peng} shows that changing either convention can give a closed term of an empty datatype. We give a common conclusion at every universe level without adding a datatype to the target. Put
\begin{equation*}
 \mathsf{Abs}_i=\prod_{B:\U_i}\uparrow B:\U_{i+1}\,.
\end{equation*}
If the old theory has a model containing an empty fiber at level~$i$, a closed term of~$\mathsf{Abs}_i$ would give a point of that fiber. This separation applies to the graded theory under the stated size hypothesis. In the simplicial interpretation one can choose a strictly increasing sequence of inaccessible bounds, using the univalent classifier of small Kan fibrations at each bound~\cite{KLmodel,Sh}. The empty fibration over the point is classified at every level. Choose each successive bound above the preceding universe and its decoding, and classify both there. The resulting pullback squares give the lift and its natural term bijection. The graded rules require no equality between type formers chosen at different bounds.

In a function type involving two levels we lift the lower type to the higher level and use the natural term bijection when writing applications. In particular the lift in~$\mathsf{Abs}_i$ disappears when we read the body at level~$i$. The following two constructions already yield the open judgment~$B:\U_i\vdash b:B$. We distinguish a conversion used when a function is checked from the conversions used later when it is applied.

\subsection{Interval-valued face quantification}
Here we specify extra operations, since the dimensions of~$C$ are external. Assume a witness type~$\mathsf{IsOne}(u)$ with canonical witness at~$1$, and allow a typed function in two dimension parameters to be specialized to equal parameters. A partial system of types on a face can be evaluated at a witness of that face. At an endpoint where a branch is defined, evaluation computes to that branch for every such witness. Assume transport from the initial to the final type along any total line of types.
\begin{proposition}\label{prop:face}
Under these rules and interval reversal, consider the interval-valued expression
\begin{equation*}
 F(x,y)=\mathsf{forall}_{k}\big(k\vee(x\wedge\neg y)\big)
\end{equation*}
with open reduction~$F(x,y)\equiv x\wedge\neg y$ and diagonal reduction~$F(x,x)\equiv0$. Then~$\mathsf{Abs}_i$ is inhabited at each level~$i$.
\end{proposition}
\begin{proof}
The open conversion checks the identity function at
\begin{equation*}
 c(x,y):\mathsf{IsOne}(\neg F(x,y))\longrightarrow
                  \mathsf{IsOne}(\neg x\vee y)\,.
\end{equation*}
Apply this \emph{typed function} at $(x,x)$ to the canonical witness of $1$. This supplies $w_x:\mathsf{IsOne}(\neg x\vee x)$. For any $B:\U_i$, prescribe a partial line of types by
\begin{equation*}
 D_B(x)=\big[(x=0)\mapsto(B\to B),\ (x=1)\mapsto B\big]\,.
\end{equation*}
Evaluation at~$w_x$ turns this partial system into a total line with~$D_B(0,w_0)\equiv(B\to B)$ and~$D_B(1,w_1)\equiv B$. Transporting the identity of~$B$ along the line gives an element of~$B$. Abstract over~$B$.
\end{proof}

This use of the open conversion precedes diagonal specialization. It needs no assumption that a checker's conversion procedure is globally stable under substitution.

In~$C$ the value of~$\forall$ is a face, to which interval reversal cannot be applied. Even for a dimension-valued expansion as in Corollary~\ref{cor:notation}, the two conversions cannot coexist. If~$Q_i$ presents universal face quantification, then~$Q_i(i\vee x)$ has face~$(x=1)$. Among the six unary De Morgan expressions only~$x$ has that face, as is seen at the two endpoints. Substitution forces~$Q_i(i\vee(x\wedge\neg x))=x\wedge\neg x$. The result has empty face but is nonzero as a dimension, as witnessed by the middle element of the three-element De Morgan chain.

\subsection{Mixed-level gluing}
\begin{proposition}\label{prop:glue-bad}
Suppose~$\Glue$ over the empty face is assigned the level of the local type independently of the level of the base, with empty systems and the judgmental ungluing equation. Then~$\mathsf{Abs}_i$ is inhabited at each level~$i$.
\end{proposition}
\begin{proof}
In context~$B:\U_i$ take local type~$B$, base~$\U_i:\U_{i+1}$ and the empty system with values in~$\Eqv_{i+1}(\uparrow B,\U_i)$. The resulting~$U:\U_i$ comes with maps
\begin{equation*}
 c:\U_i\to U,\qquad E:U\to\U_i,\qquad E(cA)\equiv A
\end{equation*}
by gluing and ungluing. The type~$U$ is small, so the dependent products over~$U$ used below can themselves be coded in~$U$. We detail the diagonal argument of Hurkens~\cite[\S3]{Hurkens} in the form of~\cite[Prop.~8.1]{Peng}.

Write~$[a]=E(a)$, $P X=X\to U$ and~$H X=P X\to U$. Form the small type
\begin{equation*}
                  V=\prod_{a:U}\big((H[a]\to[a])\to H[a]\big)\,.
\end{equation*}
Define~$t:HV\to V$, $r:V\to HV$ and~$s:V\to V$ by
\begin{align*}
 t(h)(a)(f)(p)&=h(\lambda x.\,p(f(x(a)(f))))\,,\\
 r(x)&=x(cV)(t)\,,\qquad s(x)=t(r(x))\,.
\end{align*}
The conversion~$[cV]\equiv V$ makes the second line well typed. Expansion gives
\begin{equation}\label{eq:diagonal}
                 r(t(h))(p)\equiv h(p\circ s)\,.
\end{equation}
For~$p:PV$ and~$x:V$ put
\begin{align*}
 C(p)&=\prod_{x:V}\big([r(x)(p)]\to[p(x)]\big)\,,\qquad
 w=t(\lambda p.\,c(C(p)))\,,\\
 D(x)&=\prod_{p:PV}\big([r(x)(p)]\to[p(sx)]\big)\,.
\end{align*}
By~\eqref{eq:diagonal}, $[r(w)(p)]\equiv C(p\circ s)$ and~$r(sx)(p)\equiv r(x)(p\circ s)$. Hence for~$k:C(p)$ the function~$\lambda x.\,k(sx)$ has type~$C(p\circ s)$. This gives
\begin{equation*}
 L_p(k)=k(w)(\lambda x.\,k(sx)):[p(w)]\,,\qquad
 d=\lambda p.\,L_{p\circ s}:D(w)\,.
\end{equation*}
The second conversion also gives~$S_x:D(x)\to D(sx)$ by~$S_x(h)(p)=h(p\circ s)$. Finally take~$\delta(x)=c(D(x)\to B)$. For~$k:[r(x)(\delta)]$ and~$h:D(x)$ the value~$h(\delta)(k)$ has type~$D(sx)\to B$. Thus
\begin{equation*}
 b=\lambda x\,k\,h.\,h(\delta)(k)(S_x(h)):C(\delta)\,,\qquad
 L_\delta(b)(d):B\,.
\end{equation*}
Abstraction over~$B$ gives the claim.
\end{proof}

With same-level gluing, the first formation already fails. The base~$\U_i$ requires level~$i+1$, and lifting the local type to that level no longer supplies~$U:\U_i$.

\subsection{Checks in Cubical Agda}
The source archive at \href{https://doi.org/10.5281/zenodo.25283037}{doi:10.5281/zenodo.25283037} includes two modules adapted from~\cite[App.~B]{Peng}. They implement Propositions~\ref{prop:face} and~\ref{prop:glue-bad}. Both use the distributed built-ins with~\texttt{-{}-safe -{}-cubical}. We checked both files in Agda~2.8.0 and~2.9.0 with the commands
\begin{center}\small
\begin{tabular}{@{}l@{}}
\texttt{agda -{}-no-libraries -{}-ignore-all-interfaces -{}-double-check HigherFace.agda}\\
\texttt{agda -{}-no-libraries -{}-ignore-all-interfaces -{}-double-check HigherGlue.agda}
\end{tabular}
\end{center}
Both versions accept both modules, each of which defines~\texttt{absurd} at an arbitrary level. In~\texttt{HigherFace}, the checker accepts~\texttt{convert} at the open type and accepts~\texttt{itIsOne} as its last argument in the diagonal call in~\texttt{witness}. The initial endpoint of~\texttt{line} is the endomorphism type of the target. In~\texttt{HigherGlue}, the target itself serves as the local type on the empty face. The equation~$E(cA)\equiv A$ enters when~\texttt{r} instantiates its argument at~\texttt{c V}.

Two changes isolate the critical steps. Replacing the body of~$F$ by~$x\wedge\neg y$ causes both versions to reject~\texttt{itIsOne} in the diagonal application. Fixing the base-level argument of~\texttt{primGlue} to the local level causes both to reject the universe used as base. In Agda~2.9.0 the original face example also checks with~\texttt{-{}-cubical=no-glue} in place of~\texttt{-{}-cubical} in the module options. The Agda checks cover only the two counterexamples for the indicated primitives and versions.

\end{document}